\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{pine}{HTML}{006453}
\definecolor{ink}{HTML}{122F35}
\usepackage[colorlinks=true,allcolors=pine,pdfencoding=auto,
 pdftitle={A 15/8 mean size criterion for Frankl's union-closed sets conjecture},
 pdfauthor={Shenhao Huang},pdfsubject={Research draft, version 1. Primarily AI-generated, without independent human peer review.},
 pdfkeywords={Frankl conjecture, union-closed sets, Reimer, mean set size, Lean 4}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\rev}{4fd0be198367ab9967e4a54857db47d90385063d2a44c6ce5d3e5b8304215ddc}
\newcommand{\src}[2]{\href{https://github.com/shenhuang343/frankl/blob/\rev/#1}{#2}}
\newcommand{\tree}{\href{https://github.com/shenhuang343/frankl/tree/\rev}{source tree}}

\newcommand{\sid}[1]{\src{formal/Frankl/#1.lean}{\texttt{#1}}}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{pine} EXTREMAL SET THEORY \quad / \quad RESEARCH PREPRINT \quad / \quad v1}
\par\medskip
\noindent{\color{ink}\LARGE\bfseries A 15/8 mean size criterion for Frankl's\\[3pt]union-closed sets conjecture}\par\medskip
\noindent\href{https://orcid.org/0009-0009-0442-9959}{\textbf{Shenhao Huang}}
\hfill 29 December 2026\par
\noindent{\small Southwest Petroleum University \enspace $\cdot$ \enspace
\href{https://orcid.org/0009-0009-0442-9959}{ORCID 0009-0009-0442-9959}}\par\medskip
\hrule\smallskip
\newcommand{\ep}{\varnothing}
\newcommand{\lo}{\operatorname{lo}}
\newcommand{\hi}{\operatorname{hi}}
\begin{abstract}
A finite union-closed family of $m$ distinct finite sets, at least one
nonempty, has an element in at least half its sets if its mean set
size is at most $\tfrac12\log_2 m+15/8$. The test may also be applied
after adjoining the empty set. We charge incidences on a fixed set of
columns throughout a sequence of deletions. The sequence can be chosen
before the columns, so two choices of columns constrain the same three
nested faces. A relative form of Reimer's inequality supplies the
gain at each step. Lean verifies the implication from 90 local score
estimates to the criterion. The proof of those estimates uses 5,069
certificate leaves checked outside Lean.
\end{abstract}
\noindent{\small\textbf{Status.} Primarily AI-generated by OpenAI Codex.
The author's understanding of the arguments is partial.
There has been no independent human peer review.}

\section{Result}
A family $P$ of distinct finite sets is \emph{union-closed} if
$R\cup S\in P$ for all $R,S\in P$. Call the members rows, the elements
of their union columns, and a column \emph{abundant} if it occurs in
at least half the rows. Frankl's conjecture asserts that a finite
union-closed family with a nonempty row has an abundant column
\cite{survey}. Write $w(P)=\sum_{R\in P}|R|$ and use binary logarithms
except for $\ln$. Reimer's lower bound on the mean is
$\frac12\log |P|$~\cite{reimer}.

\begin{theorem}\label{thm:main}
Let $P$ be finite and union-closed with a nonempty row. Take either
$m=|P|$ or $m=|P\cup\{\ep\}|$. If
\begin{equation}\label{eq:main}
 \frac{w(P)}m\le\frac12\log m+\frac{15}8
 \qquad\text{equivalently}\qquad 2^{8w(P)}\le m^{4m}2^{15m},
\end{equation}
then $P$ has an abundant column.
\end{theorem}
For example, a counterexample with 731 rows must have total size at
least $4\,848$, or $4\,856$ if it omits $\ep$. These follow by
comparing integer powers in~\eqref{eq:main} at $m=731,732$.
The general conjecture remains open.

The gain over the $8/5$ criterion of the earlier draft~\cite{old}
is $11/40$ in mean size. The distinction between a family and its
restrictions is central to this improvement. When a column is
deleted together with all rows using it, the remaining rows need
no longer have small column frequencies. We retain a bound from
the original family by recording how often selected columns occur
in the rows lost along the way.
\clearpage

\subsection{The role of column frequencies}
For $J(x)=x\log x$ with $J(0)=0$, set
\[
 E(H)=2w(H)-J(|H|),\qquad K(H)=4|H|-E(H).
\]
Assume \emph{strict failure}, meaning every column occurs in strictly
fewer than $m/2$ rows, with $m=|P|$. Our goal is $K(P)<m/4$.
For a set $V$ of columns put $P_V=P\cap 2^V$. This restriction discards
whole rows. It preserves union closure, but a column of $P_V$ can be
abundant there. A weaker condition survives every such restriction.
For $i\in V$ write
\[
 U_i(P,V)=\{Y\subseteq V:\ \exists R\in P,\ i\in R\subseteq Y\}.
\]
The \emph{internal condition} is
\begin{equation}\label{eq:int}
 6\min_{i\in V}|U_i(P,V)|<2^{|V|}\quad
   \text{for every nonempty } V\subseteq\bigcup P .
\end{equation}

We use two earlier results, stated here with their hypotheses.
\begin{itemize}
\item A finite union-closed family with strict failure satisfies
\eqref{eq:int}. This is the internal row lemma of
\cite[Section 5]{old}, also proved in \sid{InsideDensity}.
We recall its proof in Appendix~\ref{app:local}.
\item The internal mean theorem of \cite{gap}
(\src{average/refinement.md}{proof and tables}, \sid{SharpGlobal})
states that a finite union-closed family $H$ satisfying~\eqref{eq:int}
with $s=|H|\ge10$ has
\begin{equation}\label{eq:internalmean}
 E(H)>\left(\frac{28}{15}+\log(16/5)\right)s>3.544s .
\end{equation}
We use this result as an input. Its coefficient is optimal under
the internal hypothesis alone.
\end{itemize}

The earlier repository draft~\cite{old} proved an additive constant
$8/5$ directly from~\eqref{eq:int}. Even the sharp coefficient
in~\eqref{eq:internalmean} gives only $1.772369\ldots$ in the mean.
To reach $15/8$ we return to the actual column frequencies in $P$.
The \src{average/adjacent.md}{intermediate $11/6$ argument} constrained
two consecutive faces by counting incidences on the smaller ground.
Here the same incidences enter a second quantity whose increments can
be estimated along the entire deletion sequence. We compare it for
two different choices of the ground. Sections~\ref{sec:trace}
and~\ref{sec:increments} give the new inequalities.
Section~\ref{sec:lp} combines them by rational arithmetic.

The proof uses the minimum-shadow ordering of Aguilera~\cite{ag}
and Long~\cite{long}. Aguilera~\cite{agnew} also gives hypotheses
forcing the mean to reach half the ground-set size. Our hypothesis
is an upper bound on the mean in terms of the row count, and our
conclusion concerns a single column. Lu and Raz~\cite{luraz} discuss
limitations of the interval method alone. All terminating decimals
in inequalities denote exact rational numbers.

\section{Preparatory bounds}
\subsection{Small faces and the starting size}
Every subfamily inherits~\eqref{eq:int}. It excludes nonempty rows
of size below three, by testing the row itself. On any $v\ge2$
columns it allows at most $v-2$ triples. A minimizing column is in
at most one such triple, since two through it have upper shadow
density at least $2/8-1/16>1/6$. Delete this column and repeat.

For an internal union-closed family $H$ with $s$ rows and support
$S$ of size at least four, counting relative to four gives
\begin{equation}\label{eq:excess}
 w(H)\ge4s-6+\sum_{R\in H,\ R\ne S}(|R|-4)_+ ,
 \qquad x_+=\max(x,0).
\end{equation}
Indeed the top row contributes $|S|-4$, triples cost at most $|S|-2$,
and the empty row costs at most four. Smaller supports allow at most
two rows. Consequently
\begin{equation}\label{eq:base}
 s\le9\ \Longrightarrow\ K(H)\le23/5,\qquad
 s\ge10\ \Longrightarrow\ K(H)\le .456s .
\end{equation}
For $s\le2$ use the minimum nonempty size. For $s=3,4$ the top
has size at least four and $w(H)\ge3(s-1)+1$. For $5\le s\le9$
bound $K(H)$ by $J(s)-4s+12$ at the two endpoints by convexity.
The second assertion follows from~\eqref{eq:internalmean}.

\begin{lemma}\label{lem:39}
Every strict failure with a nonempty row has $m\ge39$.
\end{lemma}
\begin{proof}
Suppose otherwise and take one with as few rows as possible.
For $m\le4$, only the top could be nonempty, since any column of
another row occurs at least twice. This gives $m\le2$ and an abundant
column. Thus $m\ge5$. Retain one representative per distinct nonzero
column, viewing columns as subsets of the rows. This preserves all
row distinctions, union closure and strict failure. Write $n$ for
the new width, $d=\lfloor(m-1)/2\rfloor$ and $w'$ for the new total.

For each $i$ the union $C_i$ of the rows avoiding $i$ is a proper
row. It misses precisely the columns contained in column $i$.
The $C_i$ are distinct. Choose a maximal column $i$. The family
avoiding it has at least $m-d$ rows and fewer than $m$, so by
minimality some column is abundant there. Take a maximal column
$j$ above that column. Then $j\ne i$ and it occurs in the
top and in every $C_v$ for $v\ne j$. Among these $n$ rows at most
one misses $i$. Hence
\[
 n+\lceil(m-d)/2\rceil\le d+1,\qquad 2n\le3d+2-m .
\]
For $m=5$ this contradicts $2^n\ge m$. Otherwise
$nd\ge w'\ge4m-6>7d$, so $n\ge8$. Thus $31\le m\le38$ and $n\le9$.

Each $C_i$ contains at least $m-d>10$ rows. On five or fewer points
there are at most ten internal rows, by the triple bound and the
numbers of larger subsets. Thus $|C_i|\ge6$. Order the columns in
a linear extension of reverse inclusion. The $r$th avoiding union
contains the first $r-1$ columns. From~\eqref{eq:excess},
\[
 w'\ge4m-6+\sum_{r=1}^n\big(\max(6,r-1)-4\big).
\]
This gives at least $4m+10$ for $n=8$ or $4m+15$ for $n=9$, both greater
than $n(m-1)/2$ in the stated range.
\end{proof}

\subsection{A relative form of Reimer's bound}
On a common set $V$, write $D\vee B$ for all unions of one row from
each family, and $\uparrow B$ for all supersets in $V$ of members of $B$.
\begin{lemma}\label{lem:relative}
If $D\vee B\subseteq B$ and $M=2^{|V|}$, then
$|D|\,|\uparrow B|\le M|B|$. If further $B$ is union-closed,
$e=|B|>0$ and $|D|>0$, then
\begin{equation}\label{eq:relative}
 2w(B)\ge e(2\log |D|-\log e).
\end{equation}
\end{lemma}
\begin{proof}
In fact $D\vee B\subseteq C$ implies $|D|\,|\uparrow B|\le M|C|$.
Split all three families at any coordinate, erasing it from the
upper face. The inclusions
\[
 (D_0\cap D_1)\vee B_0\subseteq C_0\cap C_1,\qquad
 (D_0\cup D_1)\vee(B_0\cup B_1)\subseteq C_0\cup C_1
\]
give an induction on dimension, trivial in dimension zero. If $a,b$
are the intersection and union sizes for $D$ and $u,v$ the two face
sizes of $\uparrow B$, the induction gives
$M|C|/2\ge au+bv\ge(a+b)(u+v)/2$ since $a\le b$ and $u\le v$.

Apply Reimer's rising map~\cite{reimer,rodaro} to $B$. Visit each
coordinate once, simultaneously adding it to a current row precisely
when the enlarged row is absent. The moves are injective. The family
becomes increasing in the visited coordinates, and it stays stable
under unions with every original $B$-row. Indeed for a moved row
use the extension of its old union, and for a retained row both
the union and its extension were present. The same argument for
adding a previously visited coordinate shows that its increasing
property persists.

If $R\in B$ lies inside the final position $f(X)$ of $X\in B$ then
$R\subseteq X$. Otherwise, just before the move first completing
$R$, the union with $R$ would have supplied the absent extension.
Thus the intervals $[X,f(X)]$ are disjoint inside $\uparrow B$.
By the first assertion and Jensen's inequality,
\[
 \sum_X 2^{|f(X)|-|X|}\le Me/|D|,\qquad
 \sum_X (|f(X)|-|X|)\le e\log(M/|D|).
\]
The complements of the final positions form a downset of size $e$.
Its total size counts its internal edges, at most $J(e)/2$ by cube
edge isoperimetry (Appendix~\ref{app:local}). Subtraction proves
\eqref{eq:relative}.
\end{proof}

\section{Charging traces on a common deletion sequence}\label{sec:trace}
Start at the full support. From a current set $S$ of columns choose
$i$ minimizing $|U_i(P,S)|$, delete $i$ and retain just $P_{S\setminus\{i\}}$.
In a single deletion write $H$ for the current family, $H'$ for
the retained family, $s=|H'|$, $t=|H|-s$, $M=2^{|S|-1}$.
Use $\Delta F=F(H)-F(H')$ for any quantity $F$.

Choose reference columns $L$ that survive the deletion and fix
$\ep\ne D\subseteq P_L$. Define
\[
 Q(H)=2\sum_{R\in H}|R\cap L|+J(|H|)-2|H|\log |D|.
\]
Strict failure immediately gives
\begin{equation}\label{eq:q0}
 Q(P)\le |L|m+J(m)-2m\log |D|.
\end{equation}
\begin{lemma}\label{lem:q}
For every such reference pair,
$\Delta Q\ge J(s+t)-J(s)-J(t)$.
\end{lemma}
\begin{proof}
Group the $t$ deleted rows by their part outside $L$. Their traces
on $L$ within a group are distinct, union-closed and stable under
union with $D$, because the exterior stays fixed, including $i$.
When $t>0$ a group of $e$ rows therefore contributes at least
$e(2\log |D|-\log t)$ to twice the deleted trace size, by
Lemma~\ref{lem:relative}. Sum over groups. For $t=0$ both sides vanish.
\end{proof}

\begin{proposition}\label{prop:speed}
If $M\ge v_0(s+t)$, then $\Delta E\ge h_0t$ and
$\Delta(E+Q/5)\ge rt$ with the following rates. The first
inequality requires no reference pair.
\[
\begin{array}{c|rrrr}
 v_0&7&8&10&12\\ \hline
 h_0&3.9416&4&4&4\\
 r&4.68&4.72&4.77&4.81
\end{array}
\]
\end{proposition}
We prove this in Section~\ref{sec:increments}. First consider how
to recover the cost of introducing $Q$ when comparing the endpoints.

Choose $k$ so $7m/4\le N=2^k\le7m/2$. The support has size
greater than $2w(P)/m>\log m+3.544$ by~\eqref{eq:internalmean}
and Lemma~\ref{lem:39}, hence at least $k+2$. Delete down to
dimension $k$. Denote the final three grounds in reverse order by
\[
 V,\qquad W=V\cup\{i\},\qquad U=W\cup\{j\}.
\]
Let $A=P_V,B=P_W,C=P_U$ have counts $X,Y,Z$ and values
$a,b,c$ of $K$ respectively. Put $g=K(P)$. We have
$0\le X\le Y\le Z\le m$. For any $v_0m\le4N$ every deletion
through the one landing on $C$ meets the corresponding hypothesis
of Proposition~\ref{prop:speed}. Summing gives
\begin{align}
 g&\le c+(4-h_0)(m-Z),\label{eq:root}\\
 g&\le c+(4-r)(m-Z)-\tfrac15\big(Q(C)-Q(P)\big).\label{eq:trace}
\end{align}
The first line includes $Z=0$. The second holds for every reference
pair supported in $U$, since the entire order was chosen independently
of that pair.

For $u>0$ put
\[
 R(u)=2Z\log(Z/u)+2m\log(u/m)-m\log(N/m).
\]
For the choices $(D,L)=(A,V),(B,W)$ respectively, whenever $D$
is nonempty, we obtain
\begin{align}
 Q(C)-Q(P)&\ge4Z-c+R(X)-2((Z-Y)+(Z-X)),\label{eq:A}\\
 Q(C)-Q(P)&\ge4Z-c+R(Y)-2(Z-Y)-m.\label{eq:B}
\end{align}
Indeed $2w(C)=4Z-c+J(Z)$. In $C$, column $j$ occurs exactly
$Z-Y$ times and $i$ at most $Z-X$ times. Subtract twice the
corresponding losses and apply~\eqref{eq:q0}. The extra $m$ in
the second line comes from $|W|=k+1$. Thus the larger reference
set retains more incidences but allows a larger initial value of
$Q$. Both inequalities constrain the same $g$ and $c$.

\section{Bounds at one deletion}\label{sec:increments}
On the remaining $n=\log M$ columns let $\mathcal D_0=H'$ and let $\mathcal D_1$
be the deleted rows with the chosen column stripped off. Then
$\mathcal D_0\vee\mathcal D_1\subseteq\mathcal D_1$, $\mathcal D_1$ is union-closed, and
\[
 h=|\uparrow\mathcal D_1|/M<1/3,\qquad sh\le t,\qquad
 2|U_j(\mathcal D_0\cup\mathcal D_1,S\setminus\{i\})|\ge Mh\quad(j\ne i,\ j\in S).
\]
These follow from~\eqref{eq:int}, Lemma~\ref{lem:relative} and
projection of each original shadow with at most two preimages per
point. Set
\[
 T=2w(\mathcal D_1)-nt,\qquad S_1(u)=(ut-T)/M.
\]
We have $\Delta E=2t+nt+T-J(s+t)+J(s)$. Assume $t>0$, since
otherwise all increments vanish. Put $\xi=s/t$, $v=M/(s+t)$,
$\rho=2v$ and $f(x)=x\log(1+1/x)$ with $f(0)=0$. The function $f$
is increasing by $\ln(1+z)\ge z/(1+z)$. Lemma~\ref{lem:q} gives
\begin{align}
 \Delta E/t &=2+\log v+T/t-f(\xi),\label{eq:increment}\\
 \Delta(E+Q/5)/t &\ge2+\log v+T/t-\tfrac45 f(\xi)
                         +\tfrac15\log(1+\xi).\label{eq:weighted}
\end{align}

\subsection{Uniform bounds for sparse faces}
The following estimates on $T$ are proved in Appendix~\ref{app:local}.
For $q>0$ with $qh\le t$, write $d_q=n-\log q$.
\begin{equation}\label{eq:sparse}
\begin{array}{ll}
 h\le1/11 & T/t\ge15/4-d_q,\\
 1/11\le h\le1/6,\quad M\ge32q & T/t\ge18/5-d_q,\\
 1/6\le h\le1/3 & T/t\ge-2d_q/5 .
\end{array}
\end{equation}
We first obtain $\Delta E\ge4t$ when $h\le1/11$ or $v\ge64$,
and $\Delta E\ge4t$ also when $h\le1/6$ and $v\ge32$.
In the first two lines of~\eqref{eq:sparse} take $q=s+t$ if
$s\le5t$, and $q=s$ otherwise. In the indicated ranges the relevant
conditions hold, and
\[
 f(\xi)+\log((s+t)/q)\le6\log(6/5)<1.6 .
\]
Indeed the second case uses that $(x+1)\log(1+1/x)$ decreases.
This proves the assertion there by~\eqref{eq:increment}.

In the third line take $q=\max(s,3t)$. Put $T_0=1/\ln 2$,
$T_-=1.44269$, $T_+=1.4427$. The bounds $T_-<T_0<T_+$ follow
by summing $2\sum_{i\ge0}3^{-2i-1}/(2i+1)$ for $\ln2$ through
$i=6$ with a geometric error bound. We have
\[
 F(\xi):=f(\xi)+\tfrac25\log((s+t)/q)\le T_0.
\]
Up to $\xi=3$ the expression increases. For $x=\xi\ge3$, use the
trapezoidal upper bound on the integral of $1/u$ over $[x,x+1]$,
\[
 F(x)=(x+.4)\log(1+1/x)\le
 T_0\frac{(x+.4)(x+.5)}{x(x+1)}\le T_0 .
\]
Hence $\Delta E/t\ge 2+.6\log v-T_0>4$ when $v\ge64$.

Now let $v\ge64$. We claim $\Delta(E+Q/5)\ge4.81t$.
For $h\le1/6$ take $q=\max(s,6t)$ except that when $s<2t$
we take $q=2(s+t)$. These choices satisfy $qh\le t$ and $32q\le M$.
For $s\ge2t$,
\[
 \frac{J(s+t)-J(s)}t\le\log q+1.6
\]
by monotonicity in $s$ up to $6t$ and the preceding decreasing
function thereafter, using $7\log(7/6)<1.6$. Thus
\[
 \tfrac45 f(\xi)-\tfrac15\log(1+\xi)+\log((s+t)/q)
 \le \tfrac{32}{25}-\tfrac15\log6<.79.
\]
For $s<2t$ the left side is at most $.8T_0-1$. Use~\eqref{eq:weighted}
and~\eqref{eq:sparse} to obtain the claim.
For $h\ge1/6$ return to $q=\max(s,3t)$. The quantity
\[
 \tfrac45 f(\xi)-\tfrac15\log(1+\xi)+\tfrac25\log((s+t)/q)
\]
increases up to $\xi=3$ and for $\xi\ge3$ is bounded above by
$.8T_0-.2(.4\log3+.6\log4)<.79$, by the estimate on $F$.
Now $2+.6\log v-.79\ge4.81$, as required.

\subsection{Finite score bounds}
For the split above, $S_1(u)\le D_u$ whenever $xh\le1$, with
entries given below. Each column retains its preceding entry until
a new one appears. These are precisely P, Q1 and the 26 additional
bounds in the \src{average/signed.md}{signed mean calculation}.
Appendix~\ref{app:local} specifies the reduction and certificates.
\begin{center}\small
\begin{tabular}{rrrr@{\qquad\qquad}rrrr}
\toprule
$x$&$D_{3/2}$&$D_1$&$D_0$&$x$&$D_{3/2}$&$D_1$&$D_0$\\
\midrule
3&.03&.018&.0068&6&.01786&.01209&.0058\\
3.8&.0296&&&7&.0157&.01068&.0053\\
4&.0294&&&8&.0148&.01010&.0051\\
4.1&.0283&&&8.5&.0136&.00931&.00471\\
4.25&.02685&&&9.25&.0126&.00864&.00437\\
4.5&.02436&.0163&&10&.01145&.00793&.004\\
5&.02065&.01209&.0058&&&&\\
\bottomrule
\end{tabular}
\end{center}
For $x\le\xi\le y$ take the strongest entries at or below
$\max(3,x)$, since $\xi h\le1$. Then $T/t\ge u-D_u(1+y)v$.

\begin{lemma}\label{lem:rate}
Whenever $\rho\ge L$, we have $\Delta E\ge r_0t$ for each displayed
pair $(L,r_0)$. Also $\rho\ge8$ implies $\Delta E\ge3.87t-.074s$.
\[
\begin{array}{c|rrrrrrr}
 L&7.5&8&8.5&9&10&10.5&11\\
 r_0&3.5106&3.5694&3.6225&3.6706&3.7536&3.7894&3.8218\\ \hline
 L&11.5&12&12.5&13.5&14.5&15&16\\
 r_0&3.8511&3.8774&3.9011&3.9416&3.9734&3.9866&4
\end{array}
\]
\end{lemma}
\begin{proof}
By the uniform bounds it suffices to consider $h>1/11$,
$\xi\le11$, $\rho\le128$, and $\rho\le64$ if $\xi>6$.
Use successive endpoints for $[x,y]$ from
\[
 0,\ 2.4,\ 3.4,\ 3.8,\ 4,\ 4.1,\ 4.25,\ 4.5,\ 5,\ 6,\ 7,\ 8,\ 8.5,\ 9.25,\ 10,\ 11 .
\]
On $[L,22]$, $[22,42]$, $[42,128]$ for $\rho$ use
$u=3/2,1,0$ respectively, ending the last at 64 if $x\ge6$
and assigning $\xi=6$ to the preceding interval. By~\eqref{eq:increment}
the test at either endpoint $z$ of each interval is
\[
 1+\log z+u-f(y)-D_u(1+y)z/2\ge r_0.
\]
Use $(L,r_0)=(8,3.87-.074x)$ for the extra assertion.
Concavity gives the interval. For reproducibility the last two
intervals pass even at $r_0=4$. The first interval has slack above
$.00001$ using the logarithm series described below, and the last
two pass with logs rounded outward to multiples of $2^{-14}$
(\src{average/check_pairs.py}{pair rates} and
\src{average/check_signs.py}{signed rates}).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:speed}]
For the unweighted rates use Lemma~\ref{lem:rate} at $13.5$ and 16.
If $\xi\ge6$, Lemma~\ref{lem:q} gives
$\Delta Q/t\ge7\log7-6\log6>4.1$, and $r-h_0\le.82$.
We already treated $v\ge64$. Otherwise take successive $[x,y]$ from
\[
 0,\ 2,\ 3.25,\ 3.8,\ 4,\ 4.1,\ 4.25,\ 4.4,\ 4.5,\ 5,\ 6 .
\]
For each interval in the next table test both endpoints $z$ by
\begin{equation}\label{eq:finite}
 2+\log z+u-.8 f(y)+.2\log(1+x)-D_u(1+y)z\ge r .
\end{equation}
\[
\begin{array}{c|ccccc}
 v &[7,8]&[8,10]&[10,12]&[12,18]&[18,64]\\
 u&1.5&1.5&1&1&0\\
 r&4.68&4.72&4.77&4.81&4.81
\end{array}
\]
These 100 endpoint tests have slack at least
$207463/33342750$ with the log enclosures in
Section~\ref{sec:lp}. Concavity in $v$ and~\eqref{eq:weighted}
give the result, using the interval to the right at a threshold.
\end{proof}

\section{The rational calculation on three faces}\label{sec:lp}
We describe the inequalities, including the numerical choices needed
to reproduce the result from the split tree. First take either tuple
\[
 (u,v,D,e,f)=(X,Y,N,a,b)\quad\text{or}\quad(Y,Z,2N,b,c).
\]
Here $D$ is the size of the smaller cube and $u,v$ count the rows
before and after restoring one column.

\subsection{A joint restriction on two counts}
For $u\ge10$ put $x=u/m$, $y=v/m$, $d=D/m$. Twice the number of
incidences in the smaller ground is at most $m\log D$. Within the
larger face it equals twice the total size there minus $2(v-u)$.
Outside the larger face group the rows by exterior to the smaller
ground. Each group has at most $m-v$ rows and its traces are stable
under unions with the smaller face. By~\eqref{eq:internalmean}
and~\eqref{eq:relative} we get
\[
 m\log D>J(v)+3.5v-2(v-u)+2(m-v)\log u-J(m-v),
\]
including $v=m$. Equivalently,
\begin{equation}\label{eq:joint}
 F(x,y):=\tfrac32y+2x+J(y)-J(1-y)+2(1-y)\log x<\log d .
\end{equation}
For the following intervals $d_0\le d\le d_1$ we claim
\begin{equation}\label{eq:line}
 u+\lambda(v-u)\le P_0m+P_1D .
\end{equation}
\[
\begin{array}{cc|rrr}
 d_0&d_1&P_0&P_1&\lambda\\ \hline
 2&2.5&.3781&.0754&.448\\
 2.5&3&.4019&.0658&.457\\
 3&3.5&.4228&.0588&.462\\
 3.5&4&.4402&.0538&.463\\
 4&5&.4636&.0482&.444\\
 5&6&.4888&.0431&.406\\
 6&7&.5073&.04&.344
\end{array}
\]
Here is a reproducible check following the
\src{average/adjacent.md}{two-face calculation}.
Set $t=P_0+P_1d$, with endpoint values $\alpha,\beta$, and
$b_0=(d_0+d_1)/2$. The diagonal
$G(t)=F(t,t)=3.5t+2\log t-J(t)-J(1-t)$ is concave.
For each row the two tests
\[
 G(\alpha)\ge\log b_0+T_-(d_0-b_0)/b_0,\qquad
 G(\beta)\ge\log b_0+T_+(d_1-b_0)/b_0
\]
hold, so $G(t)\ge\log d$ by the tangent to $\log d$.
If~\eqref{eq:line} fails put $k=\lambda/(1-\lambda)$,
$\delta=y-t\ge0$, $s=1-y$ and $p=\alpha-k(1-\alpha)$.
Then $x\ge t-k\delta\ge H:=p+ks>0$.
By the tangent inequality $\log z-\log w\ge T_0(z-w)/z$,
\[
 y\log(y/t)\ge T_0\delta,\quad
 s\log((1-t)/s)\ge sT_0\delta/(1-\alpha),\quad
 H\log(x/t)\ge-kT_0\delta .
\]
Use continuity at $s=0$. Expansion gives
\[
 H(F(x,y)-G(t))\ge\delta\big(AH+s(BH-2kT_+)\big),
\quad
 \begin{aligned}
 A&=1.5-2k-\log(\beta/(1-\beta))+T_-,\\
 B&=T_-/(1-\alpha).
 \end{aligned}
\]
In all seven rows $p>0$ and
$Ap-\min(0,Ak+Bp-2kT_+)^2/(4Bk)>0$.
This bounds the bracket from below on $s\ge0$, contradicting
\eqref{eq:joint}. For these tests and Lemma~\ref{lem:rate} one
can reduce log arguments to $1\le x\le2$ by powers of two, put
$z=(x-1)/(x+1)$ and enclose $\ln x$ between
$2\sum_{j=0}^{19}z^{2j+1}/(2j+1)$ and that sum plus
$2z^{41}/(41(1-z^2))$. Divide by the corresponding enclosure of
$\ln2$. The \src{average/check_pairs.txt}{rational transcript}
records all endpoint and quadratic margins for the count bounds.

\subsection{Linear bounds for the deficits}
For $Lv\le2D$ use
\begin{equation}\label{eq:zw}
 f-e\le(4-r_0)(v-u),\qquad
 f-e\le .13(v-u)+.074u\quad(L\ge8),
\end{equation}
with the highest applicable $r_0$ of Lemma~\ref{lem:rate}.
For $Lv\le2D\le Uv$ the unrestricted score at $3/2$ gives
\[
 f-e\le (v-u)/2+D(J(v/D)-J(u/D))+.03D.
\]
Indeed apply $T\ge1.5(v-u)-.03D$ on the stripped face and add back
the deleted column. With a lower tangent to $J$ at $1/i$ for $u/D$
and an upper chord on $[2/U,2/L]$ for $v/D$, this implies
\begin{equation}\label{eq:plane}
 f-e\le p u+q v+sD
\end{equation}
for $i>0$ whenever
\[
 p\ge\log i-\tfrac12-T_-,\qquad
 \tfrac2j(\tfrac12-q-\log(j/2))\le s-.03-T_+/i\quad(j=L,U).
\]

For the trace inequalities take $u=X$ or $Y$, $0<L\le u/m\le U$
and $i,d>0$. We have
\begin{equation}\label{eq:flat}
 R(u)\ge p u+qZ+sN+tm
\end{equation}
provided
\[
 q\le2(\log i+T_-),\qquad s\le-T_+/d,\qquad
 (p+2T_+i)j+t+\log d-T_-\le2\log j\quad(j=L,U).
\]
Indeed the lower tangent to $J$ at $i$ gives
$Z\log(Z/u)\ge(\log i+T_-)Z-T_+iu$. The upper tangent to $\log$
at $d$ gives $m\log(N/m)\le(\log d-T_-)m+(T_+/d)N$.
Bound the remaining logarithm below by its chord.

\paragraph{Exact coefficients.}
For $x\ge1$ generate $\lo(x),\hi(x)$ separately. In increasing
order of positive integers $b$ use $a=\lfloor\log(x^b)\rfloor$
or $\lceil\log(x^b)\rceil$, respectively, found by integer comparison.
Take $a/b$ at the first
$80000|x^b-2^a|\le b\min(x^b,2^a)$.
All calls here succeed by $b=5000$. Write $[\,]_\uparrow,[\,]_\downarrow$
for rounding up or down to multiples of $10^{-5}$. For~\eqref{eq:plane}
set $a=2/L$, $b=2/U$, $l=\lo(L/2)$, $h=\lo(U/2)$ and use
\[
 \begin{aligned}
 p&=[\hi(i)-1/2-T_-]_\uparrow,&
 q&=[1/2+(bh-al)/(a-b)]_\uparrow,\\
 s&=\big[.03+T_+/i+\max\{a(1/2-q-l),b(1/2-q-h)\}\big]_\uparrow .
 \end{aligned}
\]
For~\eqref{eq:flat} put $H_j=\hi(1/j)$ and take $d$ to be
the midpoint of the current $N/m$ interval. Use
\[
 \begin{aligned}
 p&=[2(H_L-H_U)/(U-L)-2T_+i]_\uparrow,\qquad
 q=[2(\lo(i)+T_-)]_\downarrow,\\
 s&=[-T_+/d]_\downarrow,\qquad
 t=\big[T_- -\hi(d)+\min_{j=L,U}\{-2H_j-(p+2T_+i)j\}\big]_\downarrow .
 \end{aligned}
\]
The rounding directions imply the preceding sufficient tests.

\subsection{Coverage and positive combinations}
The finite witness is the 5,051-byte file
\src{average/weighted.json}{\texttt{average/weighted.json}} in the
pinned \tree. Its four sections use successive intervals $[l,h]$
for $N/m$ from $7/4,2,5/2,3,7/2$, with $v_0=4l$ in
Proposition~\ref{prop:speed}. Each section has three trees for
$X\ge10$, $X\le9<Y$ and $Y\le9$, in that order. The five initial
coordinate intervals, numbered from zero, are
\[
 N/m\in[l,h],\qquad X/m,Y/m\in[0,1],\qquad
 2N/Y\in[2l,\infty),\qquad4N/Z\in[4l,\infty).
\]
Read all cuts by cross multiplication, placing a zero denominator
on the unbounded side. At a node $[j,r,T_1,T_2]$ replace the upper
endpoint on axis $j$ by $r$ in $T_1$ and the lower by $r$ in $T_2$.
Both children retain equality. Leaves list the following inequalities.
\begin{itemize}
\item \texttt{dlo,dhi,xlo,xhi,ylo,yhi} are the lower and upper
bounds on the first three axes. The keys \texttt{xy,yz,zu} use
$X\le Y\le Z\le m$ respectively. The key \texttt{root}
uses~\eqref{eq:root}.
\item For the first two counts use suffixes 1 and 2. For a large
count $u\ge10$, \texttt{base} uses $K\le.456u$. For a small count
$u\le9$, \texttt{small} and \texttt{short} use $39u\le9m$ and
$K\le(23/195)m$ by Lemma~\ref{lem:39} and~\eqref{eq:base}.
\item \texttt{lineA,lineB} use~\eqref{eq:line} on the original
intervals $[l,h],[2l,2h]$, respectively, when available.
Prefixes \texttt{a,b} select the two tuples in order. Suffixes
\texttt{l,u} are the lower and upper bounds on the corresponding
last two axes. Use \texttt{z,w} for the two inequalities
in~\eqref{eq:zw} and \texttt{p} followed by $i$ for~\eqref{eq:plane}.
\item Uppercase \texttt{A,B} followed by $i$ use~\eqref{eq:trace}
with~\eqref{eq:A} or~\eqref{eq:B} respectively and~\eqref{eq:flat}.
The selected coordinate has a positive lower endpoint.
\end{itemize}

Move all terms to the left of $\le0$ in variable order
$(N,X,Y,Z,a,b,c,g,m)$. At each leaf solve over the rationals for
positive multipliers of the listed rows summing to the coefficients
of $g$ in the first eight positions. Check each component of the
resulting identity, writing the last entry as $-\gamma$.
For a leaf starting with \texttt{!}, omit this marker and solve
instead for the vector of $m$ in all nine positions.

For example, in the first section the leaf with
$X\ge10$, $X/m\le1/2$, $Y/m\le.3$ and $4N\ge9Z$
gives directly
\[
 g\le .456Y+.13(Z-Y)+.074Y+.0584(m-Z)
 \le (.4\cdot.3+.0716\cdot8/9+.0584)m
 =\tfrac{2723}{11250}m .
\]
The \src{average/check_weighted.py}{exact calculation} produces
five contradictions $m\le0$ and 83 direct bounds $g\le\gamma m$.
The largest $\gamma$ is
\[
 \frac{672581590766478031}{2696638270559026250}<\frac14 .
\]
The split tree covers the whole initial range, so $K(P)<m/4$.
This gives $2w(P)>J(m)+15m/4$ under strict failure. Adjoining
$\ep$ preserves strict failure, union closure and total size.
Contraposition proves both versions of Theorem~\ref{thm:main}.
\hfill$\square$

\appendix
\section{Local estimates and certificate reduction}\label{app:local}
This appendix spells out the mathematical inputs to the finite
checks. In particular the upper-face score estimates use no assumption
that a trace family itself has strict failure.

\subsection{Edges, classes and entry}
Let $F(j)$ count the ones in the binary expansions of $0,\ldots,j-1$,
put $o(j)=2F(j)/j$ for $j>0$, and write
$\phi(j/2^n)=(nj-2F(j))/2^n$. The cube edge theorem~\cite{hart}
bounds the internal edges of $j$ vertices by $F(j)$, attained by
the initial binary segment. Thus $\phi$ is the minimum boundary
divided by cube size. Complementation and placement in a half cube
give $\phi(z)=\phi(1-z)$ and $\phi(z)=z+\phi(2z)/2$ for $z\le1/2$.
The latter recursion also shows independence of dimension. We use
\begin{align*}
 &\phi(z)\ge z\ (z\le2/3),\qquad \phi(z)\ge2z\ (z\le1/3),\qquad
 \phi(z)\ge3z\ (z\le1/6),\\
 &\phi(z)\ge1/2\ (1/6\le z\le1/3),\qquad
 o(j)\le\min(\log j,k-1+j/2^k)\quad(k=0,1,\ldots).
\end{align*}
For the first two bounds induct simultaneously on the dyadic
denominator. For $1/2\le z\le2/3$ use
$1-z+\phi(2z-1)/2$, and below $1/3$ double the argument.
Double again for the third. For $1/6\le z\le1/4$ use
$\phi(2z)=\phi(1-2z)\ge1-2z$, and thereafter $2z$.
The logarithmic bound follows by splitting the binary segment and
using concavity of binary entropy, $H_2(p)\ge2\min(p,1-p)$.
Induction in the recursion gives $\phi(z)\ge2z(1-z)$.
For $j\le2^k$ this gives the linear bound in dimension $k$.
Otherwise use dimension $r+1$ for $2^r\le j<2^{r+1}$,
obtaining $r-1+j/2^r$. This is at most $k-1+j/2^k$
by successive comparisons down to $k$.

Consider a union-closed family $B$ on $n$ columns, stable under
union with $A$. Complement its rows to give an intersection-closed
family $\mathcal C$. On its downward closure $\mathcal K$ let
$x(y)$ be the intersection of the rows of $\mathcal C$ containing $y$.
The generators of $X\in\mathcal C$ are the $y$ with $x(y)=X$.
Write $j_X$ for their number, $J_y=j_{x(y)}$, $v(y)=1/J_y$
and $O(y)=x(y)\setminus y$. Set $v=0$ elsewhere.
The map adjoining $Z\setminus X$ injects generators of $X$
into those of $Z$ for $X\subseteq Z$ in $\mathcal C$. Hence $v$
is decreasing. Write $D(f)$ for the sum of absolute edge differences
and $M_o(f)=\sum_{y\in\mathcal K}f(y)|O(y)|$. For decreasing $f$,
$D(f)=\sum_y(n-2|y|)f(y)$. Each class has $v$-mass one, giving
\[
 2w(B)-n|B|=D(v)-2M_o(v),\qquad
 2M_o(v)\le O_*:=\sum_{X\in\mathcal C}o(j_X).
\]
Indeed omissions within a class form a downset whose total size
counts its internal edges.

On the $k$-absent face let $E_k$ be the event that no row of
$A\cup B$ containing $k$ is disjoint from $y$. On $\mathcal K$
this is equivalent to $k\in O(y)$, since $x(y)$ complements
the union of all disjoint $B$-rows and a disjoint $A$-row can
be united with any of these. Suppose $\phi(z)\ge\gamma z$ up to
the relative size of every $E_k$, with $0\le\gamma\le1$.
The truncated transfer of Long~\cite[Lemma 4]{long} in the form
of \cite[Section 4]{old} gives for $\lambda\ge0$
\begin{equation}\label{eq:transfer}
 2w(B)-n|B|\ge D(\min(v,\lambda))
  -\sum_X(1-\gamma\tau(\lambda j_X))o(j_X),\qquad
 \tau(r)=\min(1,(2-r)_+).
\end{equation}
More precisely, put $p(y)=v(y)\tau(\lambda J_y)$ on $\mathcal K$
and zero elsewhere. The \sid{CutTransfer} comparison bounds
$D((v-\lambda)_+)$ below by twice the sum, over $k$, of the
positive increments of $p\mathbf1_{E_k}$ within its face. This counts
an omission newly forced by an edge with upper endpoint $y$ at
weight $p(y)$. Each sum is at least $\gamma$ times the corresponding
mass by the directed entry lemma \cite[Section 4]{old},
\sid{CutEntry}. Adding the remaining variation and bounding
$2M_o(v-\gamma p)$ class by class gives~\eqref{eq:transfer}.

To see~\eqref{eq:int}, suppose it fails on $V$. In each nonempty
group of rows with fixed exterior to $V$ take $B$ to be their
traces and $A=P_V$. These meet the hypotheses. In the $k$-present
face the shadow $U_k(P,V)$ has relative size at least $1/3$,
so $E_k$ has relative size at most $2/3$ by complementation.
Taking $\gamma=1,\lambda=0$ proves that every group has mean trace
size at least $|V|/2$. Summing yields an abundant column in $V$.

\subsection{Proof of the three sparse estimates}
Take $A=\mathcal D_0,B=\mathcal D_1$, so each $E_k$ has relative size at most
$1-h$ by projection. The $t$ class sizes sum to $Mh$.
Thus $O_*\le t\log(Mh/t)\le td_q$ by Jensen.
If $h\le1/11$, every positive level set of $v$ has density
$z\le1/11$. Here $\phi(z)\ge\min(4z,z+1/4)\ge15z/4$
by doubling and the plateau above. Integrate its boundary over
the height to obtain $D(v)\ge15t/4$.
If $h\ge1/6$, use $\gamma=3/5,\lambda=0$ in~\eqref{eq:transfer}.
Indeed for $2/3<z\le1-h$ the plateau at $1-z$ gives
$\phi(z)\ge1/2\ge3z/5$. This proves the first and third lines
of~\eqref{eq:sparse}.

In the middle range we can take $\gamma=3/8$. For $z>2/3$
in the entry test, $1-z\in[1/11,1/3]$.
For $1-z\le1/4$ use $\phi(1-z)\ge\min(4(1-z),1-z+1/4)$,
obtained by doubling and the plateau, and otherwise use $2(1-z)$.
All level densities are at most $1/6$. Integrating their boundaries
in~\eqref{eq:transfer} gives
\[
 T\ge\sum_X H(\lambda j_X,o(j_X)),\qquad
 H(r,o)=3\min(1,r)-(1-3\tau(r)/8)o .
\]
Choose $k\ge5$ with $2^k\le M/q<2^{k+1}$. For $x=j/2^k$,
$o=o(j)$ use the inequality
\[
 \frac{6H(8x,o)+16H(4x,o)+22H(2x,o)+28H(x,o)+28H(x/2,o)}{100}
 +k-1+x\ge18/5 .
\]
To check it, replace $o$ by its upper bound $k+d-1+x/2^d$
on $[2^d,2^{d+1}]$ for $-5\le d\le1$, extending the first
to zero. The coefficient of $k$ is nonnegative and the resulting
quadratics are concave on their pieces. At $k=5$ the left side
minus three at $0,1/32,1/16,1/8,1/4,1/2,1,2,4$ is respectively
\[
 13/8,\ 1947/1600,\ 647/800,\ 247/400,\ 49/80,\ 31/50,\
 63/100,\ 63/100,\ 1.
\]
Above four the last substitution gives $x/2-1$. Average the
five heights and sum over the classes. Since $qh\le t$ and
$k-1+M/(q2^k)\le\log(M/q)$ by the log chord, this proves the
middle line of~\eqref{eq:sparse}.

\subsection{The local score certificates}
For clarity we give the precise input from the
\src{layers/README.md}{delayed transfer inequality, Sections 2--4}
and the finite test it leads to. The derivation of that inequality
uses the \src{boundary/README.md}{exit lemma, Section 1}.
Take the split above with $h\in[b,h']\subseteq[0,1/3]$.
Use a common entry rate $\gamma$ valid up to $1-b$, so the event
hypothesis holds throughout the interval. Let $x_j$ be the fraction
of cube points in classes of size $j$ and $z_r=\sum_{j\le r}x_j$.
Use $p_r=1/(r(r+1))$ and $G(z)=2(z-1/4)_+$. For integers
$\ell\ge1$, $t'\ge\ell$ (also $t'=\infty$), put
\[
 \begin{aligned}
 b_j&=\min(1/\ell,(1/j-1/\ell)_+),\\
 \sigma(R)&=\min\{1,(2-R)_+,(5/4-R/2+(1-3R/4)_+)_+\},\\
 A_j&=\frac{u+(1-\gamma\sigma(j/\ell))o(j)}{j}
       -\frac{2}{\max(j,\ell)}-b_j-(b_j-1/t')_+ .
 \end{aligned}
\]
The cited inequality, equation (6) there, is
\[
 S_1(u)\le\sum_j x_j A_j-
 \sum_{r\ge\ell}p_r\big(\phi(z_r)-2z_r-\mathbf1_{r<t'}G(z_r)\big).
\]
It requires the decreasing generator weights and the entry control
verified above. Its edge accounting groups by upper closure before
bounding omissions. The correction $\sigma$ accounts for two
incoming classes. The \src{average/sharp.md}{local application,
Section 2} gives the correspondence of hypotheses.

For a prescribed depth $d$ replace $\phi$ by the minorant obtained
from $y=\min(z,1-z)$,
\[
 \psi_0(z)=\min(2y,1-y),\qquad
 \psi_{d+1}(z)=y+\psi_d(2y)/2.
\]
The edge bounds and recursion prove this minorization. Use
$\gamma=\min(1,\inf_{0<z\le1-b}\psi_d(z)/z)$, checking the knots
and right endpoint. Average the displayed score inequality using
the leaf's positive weights normalized to sum to one. With
$\bar A_j$ the averaged coefficient, put
$C_j=p_j\Pr(\ell\le j)$ and $B_j=p_j\Pr(\ell\le j<t')$.
If $H$ terms are retained, take a nonnegative upper bound $L$
for all $\bar A_j$ with $j>H$. For the final tail beyond the
explicit checks and every $\ell$, use $(u+\log j-2)/j$, decreasing
there. Check $\psi_d-2z\ge0$ up to $h'$ and, for $t'=\infty$,
$\psi_d-2z-G(z)\ge0$ there. Other cuts have $t'=\ell$ or
$t'\le H+1$. Thus dropping the tail corrections and telescoping,
with $\bar A_{H+1}$ replaced by $L$, gives the upper bound
\[
 Lh'+\sum_{j=1}^H\left(
 (\bar A_j-\bar A_{j+1})z_j-C_j(\psi_d(z_j)-2z_j)+B_jG(z_j)\right).
\]
Maximize subject to $0\le z_1\le\cdots\le z_H\le h'$ and the leaf
bounds. All split endpoints are retained. Use the common grid of
knots and constraint endpoints. A maximal block of equal off-grid
values can move together until reaching a knot or another block,
choosing a direction of nondecreasing objective by piecewise
affinity. Thus a grid maximum exists. Successive prefix maxima or
backward suffix maxima evaluate the sum exactly on this grid.

The directly used score certificates are
\src{layers/sections/P.json}{P} (481 leaves),
\src{average/projection/Q1.json}{Q1} (95 leaves) and
the \src{average/check_signs.txt}{26 increment tables}
(1,031 leaves). Their verified upper bounds are below the caps in
Section~\ref{sec:increments}. They are a subset of the 90 used
for~\eqref{eq:internalmean}. In the other tables lower restrictions
on $z_1/h,z_2/h$ are relaxed by replacing $h$ with $b$ after cross
multiplication. The additional endpoints enter the same grid, as
detailed in~\cite{gap}.

\section{Verification and provenance}\label{sec:verify}
All repository links use the \tree{} at revision
\href{https://github.com/shenhuang343/frankl/commit/\rev}{\texttt{4fd0be198367ab99}}.
The \src{average/weighted.md}{research note} and
\src{average/verification.md}{verification guide} record the calculation.
The Lean 4 statements in \sid{FifteenEighths} include
\texttt{Frankl.WeightedGap.abundant} and \texttt{augmented}, their
integer forms and both examples at 731. Each theorem takes
\texttt{Frankl.SmallBlocks.Data} as an explicit hypothesis.
The 90 estimates in \sid{BlockCharts} comprise 50 earlier estimates,
seven endpoint estimates and 33 refinements, accounting for
$2737+332+2000=5069$ leaves. Their derivation and certificate
checks are outside the Lean kernel. The rounded and rational
implementations use shared witness data and the same mathematical
reduction.

The Lean modules \sid{TracePotential} and \sid{DoubleTrace} treat
the two reference sets. The local weighted rates are assembled in
\sid{FifthGrid}. The proof in \sid{WeightedRoot} uses
\sid{TraceLines} and \sid{TraceCover} and includes all arithmetic
and coverage arguments for the 88 regions. For the starting size,
\sid{WeightStart} uses the earlier $11/6$ criterion. Lemma~\ref{lem:39}
gives a shorter separate argument. The trapezoid estimate in
Section~\ref{sec:increments} also simplifies the written proof.

From the repository root use the pinned Lean toolchain and Python
3.10 or later. The following Bash commands check the relevant
transcripts, including one extra endpoint table P11 that Lean derives
from earlier estimates.
\begin{verbatim}
(cd formal && lake exe cache get && lake build Frankl.FifteenEighths)
set -eo pipefail
for f in check_mean projected projected_exact check_specs check_quarter \
         check_signs check_pairs check_endpoints check_refinement \
         check_weighted
do
  python3 -IBS "average/$f.py" | diff -u "average/$f.txt" -
done
python3 -IBS average/check_weighted.py --verbose
\end{verbatim}
The last script reconstructs 53 planes and 43 trace bounds, compares
the parameters with the Lean sources and checks all multiplier
identities over the rationals. The verbose output lists the multipliers.

\paragraph{AI disclosure.}
OpenAI Codex developed the arguments and generated most of the
exposition, formal proofs and computational checks in this project.
Shenhao Huang has only a partial understanding of the arguments.
The preprint has had no independent human peer review.


\begingroup\small
\begin{thebibliography}{10}
\bibitem{ag}
A.~Aguilera, \emph{Frankl's conjecture at cube density $5/48$ and with
bounded numbers of generators},
\href{https://hexagonmath.org/2612.08211v1}{Hexagon 2612.08211v1} (2026).
\bibitem{agnew}
A.~Aguilera, \emph{Laplace bounds for monotone laws, directed boundary
transport, and two-thirds thresholds for union-closed families},
\href{https://hexagonmath.org/2612.10794v1}{Hexagon 2612.10794v1} (2026).
\bibitem{survey}
H.~Bruhn and O.~Schaudt, The journey of the union-closed sets
conjecture, \emph{Graphs Combin.} \textbf{31} (2015), 2043--2074.
\bibitem{hart}
S.~Hart, A note on the edges of the $n$-cube,
\emph{Discrete Math.} \textbf{14} (1976), 157--163.
\bibitem{old}
S.~Huang, \src{docs/frankl-average-v1.tex}{\emph{Frankl's conjecture
near Reimer's average set size bound}}, repository draft v1
(28 December 2026).
\bibitem{gap}
S.~Huang, \emph{Sharp mean size under an internal shadow condition
for union-closed families}, companion preprint (2026).
\src{average/refinement.md}{Pinned proof and certificates}.
\bibitem{long}
C.~D.~Long, \emph{Frankl's conjecture at cube density $3/50$},
\href{https://hexagonmath.org/2612.08301v2}{Hexagon 2612.08301v2} (2026).
\bibitem{luraz}
K.~Lu and A.~Raz, \emph{Note on the union-closed sets conjecture
and Reimer's average set size theorem},
\href{https://arxiv.org/abs/2405.10639v2}{arXiv:2405.10639v2} (2024).
\bibitem{reimer}
D.~Reimer, An average set size theorem, \emph{Combin. Probab. Comput.}
\textbf{12} (2003), 89--93.
\bibitem{rodaro}
E.~Rodaro, \emph{Union-closed vs upward-closed families of finite sets},
\href{https://arxiv.org/abs/1208.5371v2}{arXiv:1208.5371v2}.
\end{thebibliography}
\endgroup
\end{document}